\documentclass[11pt,a4paper]{article}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
  \ifdefined\pdfliteral
    \let\OriginalNotEqual\ne
    \renewcommand{\ne}{\mathrel{\pdfliteral direct{/Span << /ActualText <FEFF2260> >> BDC}\OriginalNotEqual\pdfliteral direct{EMC}}}
  \fi
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=26mm,top=24mm,bottom=25mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,66,98}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Intersections of regular Mahler value fields over common input spaces},pdfauthor={Etsuo Kato},
  pdfkeywords={Mahler systems, transcendence degree, multiplicative dependence, field intersections}}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\begin{center}
{\LARGE\bfseries Intersections of regular Mahler value fields\\[3pt] over common input spaces\par}
\vspace{10pt}
{\large Etsuo Kato\par}
\smallskip
{\small \href{mailto:etsuokato.r@gmail.com}{\texttt{etsuokato.r@gmail.com}}\par}
\smallskip
3 January 2027
\end{center}
\begin{abstract}
Fix a class of integer bases under the relation of having a common positive power. To each rational subspace $L$ of $V=\overline{\mathbb Q}^{\times}\otimes_{\mathbb Z}\mathbb Q$ we associate the algebraically closed field $P(L)$ generated by regular values of linear Mahler systems with input classes in $L$. We prove that finite tuples from $P(L_1)$ and $P(L_2)$ have additive transcendence degrees over $P(L_1\cap L_2)$. Consequently $P$ preserves intersections of arbitrary nonempty families, and each element of $P(V)$ has a unique least finite-dimensional input space. We characterize these least spaces and realize each nonzero one by a sum of values of Fredholm series. The proof of additivity constructs common monomial coordinates by a rational retraction, specializes one block at periodic torsion points and transfers the resulting degree bounds to regular values.

\end{abstract}



\normalsize
\section{Introduction and statement}\label{sec:1}

Consider systems evaluated at $(1/2,1/3)$ and $(1/2,1/5)$. The repeated argument prevents direct application of purity for independent points \cite[Theorem 2.6, preprint numbering]{AFautomata}. Which numbers can be obtained algebraically from both families separately? We show that every such number already arises from the common argument alone if we allow all regular systems whose input classes lie in the rational span of $[1/2]$. The same principle holds for an arbitrary space of shared classes.

Put $K=\overline{\mathbb Q}\subset\mathbb C$ and write $\operatorname{acl}(S)$ for the algebraic closure of $K(S)$ in $\mathbb C$. In $V=K^\times\otimes_{\mathbb Z}\mathbb Q$ write $[a]$ for the class of $a$ and $\nu([a])=-\log|a|$. The kernel of the class map consists of roots of unity. Fix a class of integers $q\ge2$ under the relation of having a common positive power. Write $[q]z$ for coordinatewise powering when acting on a tuple.

For any rational subspace $L\subseteq V$ let $P(L)$ be the algebraic closure in $\mathbb C$ of the field over $K$ generated by all coordinates of regular values $U(\alpha)$ at tuples $\alpha=(\alpha_1,\ldots,\alpha_n)$ of arbitrary positive length for systems
\[
 U(z)=A(z)U([q]z),\qquad U\in K\{z\}^m,\qquad A\in\operatorname{GL}_m(K(z))
\]
whose base $q$ lies in this class. We suppress the fixed base class in $P(L)$. Here $K\{z\}$ is the ring of convergent power series at the origin with coefficients in $K$. Each algebraic input $\alpha_i$ satisfies $0<|\alpha_i|<1$ and $[\alpha_i]\in L$. Regularity requires $A$ and $A^{-1}$ to be defined along the entire forward orbit, starting at the point itself. Values are obtained by transport from a convergence neighborhood. Thus $P(L)=K$ if $\nu|_L=0$.

We say that $L$ supports a number or a tuple if all its entries belong to $P(L)$. For a finite tuple $U$ of numbers or functions write $d_B(U)=\operatorname{trdeg}_B B(U)$.

\begin{theorem}\label{res:1}
Let $L_1,L_2\subseteq V$ be rational subspaces and $L_0=L_1\cap L_2$. Put $P_i=P(L_i)$. For any finite tuples $u$ from $P_1$ and $v$ from $P_2$,
\[
 d_{P_0}(u,v)=d_{P_0}(u)+d_{P_0}(v).
\]
In particular
\[
 P(L_1)\cap P(L_2)=P(L_0).
\]
\end{theorem}

For instance, the fields of the planes generated by $[2],[3]$ and by $[2],[5]$ intersect in precisely $P(\operatorname{span}_{\mathbb Q}\{[2]\})$.

\medskip\noindent\textbf{Related work.} Adamczewski and Faverjon \cite[Theorem 1.1]{AFdisjoint} prove linear disjointness for algebras of one-variable Mahler values attached to inequivalent pairs of bases and points. For a fixed base class, distinct rational lines of contracting arguments give such pairs. Here we allow multivariate systems on each side and measure independence over the entire common value field. The reduction of dependent inputs to monomials in independent arguments follows the Loxton--van der Poorten construction discussed in \cite{AFaddendum} and the compression in \cite[proof of Proposition 4.4]{KatoDimension}. Our additional requirement is that the common coordinates support both periodic specialization and a convergent substitution back into the original variables.

The companion paper \cite{KatoProfiles} organizes regular values by base class and evaluation space, the span of the input classes. Call a subspace contracting if $\nu$ is nonzero on it. For a fixed base class, the principal downset of a finite-dimensional contracting space $L$ consists of all finite-dimensional contracting subspaces contained in $L$. The associated field is $P(L)$. For two finite-dimensional contracting spaces with $L_1\cap L_2=0$, the direct-sum result of \cite[Proposition~10]{KatoProfiles} already gives $P(L_1)\cap P(L_2)=K$. Theorem~\ref{res:1} and Corollary~\ref{res:5} give the intersection formula for arbitrary nonempty families of principal downsets in one base class. If the intersection of these downsets is empty, the common field is $K$. For two spaces Theorem~\ref{res:1} also gives relative additivity.

\section{Finite reduction and compression}\label{sec:2}

\noindent\textbf{Proof strategy.} We reduce to finite blocks evaluated at a common independent point. If the common space is contracting, Section~\ref{sec:3} separates the two blocks over a field of specialized functions. Section~\ref{sec:4} bounds their individual transcendence degrees from below by returning to regular values. Section~\ref{sec:5} treats the remaining case by coefficient extraction and completes the passage to arbitrary spaces.

\noindent\textbf{Specialization input.} We use \cite[Theorem 2.1]{AFdisjoint}, the scalar case of \cite[Corollary 2.5, preprint numbering]{AFautomata}. See also \cite[Theorem 1.3]{NTT} for a multivariate transcendence-degree equality. For a full system of base $Q$ at a regular algebraic tuple $\beta$ of multiplicatively independent coordinates of moduli strictly between zero and one,
\[
 d_K(U(\beta))=d_{K(z)}(U(z)).
\]
We use this equality also for direct sums in the same variables. The point may first be advanced into a common convergence domain. Shifting and iterating to a higher base power preserve the generated value field, by invertibility along the orbit. Whenever we subtract degrees we apply the theorem separately to two full systems.

\noindent\textbf{Finite reduction.} We first prove Theorem~\ref{res:1} for finite-dimensional spaces. If $\nu|_{L_i}=0$ for either $i=1,2$, then $P_i=P_0=K$ and the result is immediate. Assume otherwise. For nested spaces one tuple belongs to $P_0$, so its relative degree is zero and adjoining it does not change the other degree. We may assume the spaces are not nested.

It suffices to handle finite lists $U_*,V_*$ of full solution vectors evaluated on the respective sides. Indeed, any specified tuples $u,v$ are algebraic over fields generated by such lists on their own sides. Adjoining them to the lists changes none of the three degrees. Extend maximal independent subtuples of $u$ and $v$ separately to transcendence bases selected from the enlarged lists over $P_0$. Under additivity for the lists their concatenation generates the joint extension up to algebraicity and has length equal to its degree. It is therefore independent.

Write $d_U=d_{P_0}(U_*)$, $d_V=d_{P_0}(V_*)$ and $d_{UV}=d_{P_0}(U_*,V_*)$. Choose a finite list $C_*$ of full common value vectors such that
\[
 d_{K(C_*)}(U_*,V_*)=d_{UV}.
\]
A transcendence basis selected from the joint coordinates leaves finitely many algebraicity equations. Their coefficients in $P_0$ are algebraic over a field generated by finitely many common values. Transitivity gives the upper bound and $K(C_*)\subseteq P_0$ the lower bound. For $P_0=K$ use the empty list.

\noindent\textbf{Positive coordinates.} Let $W=L_1+L_2$, and let $S$ be the set of input classes used by these three lists. Add contracting classes spanning both sides, using constant systems if necessary. Such classes exist since adding sufficiently large multiples of one contracting basis vector to the others makes all their $\nu$-values positive.

\begin{lemma}[positive coordinates]\label{res:2}
Let $X$ be a finite-dimensional rational space and let $\psi:X\to\mathbb R$ be a $\mathbb Q$-linear functional positive on a nonempty finite subset of $X$. Then $X$ has a rational basis in which every member of the set has strictly positive coordinates and every basis vector has positive functional value.
\end{lemma}

\noindent\textit{Proof.} Extend the functional $\mathbb R$-linearly to the scalar extension of the space. In the real dual slice normalized to take value one on the first member, surround the normalized functional by a small simplex of full relative dimension inside the region of positivity. Perturb its vertices to rational points while keeping the normalized functional in the relative interior. The vertices form a dual basis and express the functional as a strictly positive linear combination. The primal basis has the required properties. In dimension one use the unique point of the slice. \hfill$\square$

Suppose $\nu|_{L_0}\ne0$ and put $s_0=\dim L_0$. Before compressing, choose a rational retraction $\lambda:W\to L_0$ with
\[
 \nu(\lambda(v))>0\quad(v\in S).
\]
Indeed, choose a rational complement of $L_0$ and a vector $\rho\in L_0$ with $\nu(\rho)>0$. Fix $L_0$ pointwise and send each complementary basis vector $c$ to $q_c\rho$, with $q_c$ rational and sufficiently close to $\nu(c)/\nu(\rho)$. The exact real ratios preserve $\nu$, so finitely many strict inequalities survive the approximation. Apply Lemma~\ref{res:2} to $\lambda(S)$ in $L_0$ to obtain a basis $u_1,\ldots,u_{s_0}$. The common coordinates of $v$ are the coordinates of $\lambda(v)$ in this basis. We add the $u_k$ to the input list before compression so that each will have a positive exponent vector in Section~\ref{sec:3}. They are contracting and their projections are themselves. The original inputs have strictly positive common coordinates. The added vectors need only have nonnegative common coordinates and are used solely to construct the chart. When $\nu|_{L_0}=0$ omit this step.

\noindent\textbf{Compression.} Pass to a common power $r$ of all bases and take a direct sum in separate variables. Apply Lemma~\ref{res:2} in $W$ to the augmented list of classes $v_i=[\alpha_i]$, obtaining a basis $w_j$ with dual $\theta_j$. Let $M$ clear the denominators of all $\theta_j(v_i)$ and choose representatives $\beta_j$ of $w_j/M$ by extracting roots. Then $-\log|\beta_j|=\nu(w_j)/M>0$ and
\[
 \alpha_i=\xi_i\beta^{a_i},\qquad a_{ij}=M\theta_j(v_i)\in\mathbb Z_{>0},
\]
where $\xi_i$ is torsion. The $\beta_j$ are multiplicatively independent.

Shift by $[r^s]$ so that the twists $\eta_i=\xi_i^{r^s}$ have orders prime to $r$, then choose $Q=r^k$ fixing every $\eta_i$. The substitutions $\eta_i z^{r^s a_i}$ commute with $[Q]$. The $k$-step matrix factors evaluated at $[Q^n]\beta$ are the original base-$r$ matrices at the iterates $s+kn+j$, $0\le j<k$. This proves regularity and ensures the rational substitutions are defined. The original vectors are recovered blockwise by invertible matrices over $K$.

Identify the exponent space with $W$ via $\gamma\mapsto\sum\gamma_j[\beta_j]$. In each compressed block the germ is a convergent series in the substituted monomials of that block, and its matrix and inverse are rational in them. Their exponents belong to the corresponding space. Write $F,G$ for the two blocks and $C$ for the compressed block corresponding to $C_*$. Inert constant coordinates may be suppressed.

Since the invertible changes preserve the generated fields block by block, applying the specialization input to $(F,G,C)$ and $C$ gives
\begin{equation}
\begin{aligned}
 d_{UV}&=d_K(F(\beta),G(\beta),C(\beta))-d_K(C(\beta))\\
 &=d_{K(z)}(F,G,C)-d_{K(z)}(C)\\
 &=d_{K(z,C)}(F,G).
\end{aligned}\label{eq:1}
\end{equation}

\section{Periodic specialization in common coordinates}\label{sec:3}

Assume $\nu|_{L_0}\ne0$. Let $e_k$ be the integral exponent vector representing $u_k$ in the $\beta$ basis. Every entry is strictly positive by the augmentation in Section~\ref{sec:2}. Choose integral vectors $b_i$ and $b'_j$ forming rational bases of $L_1\cap\ker\lambda$ and $L_2\cap\ker\lambda$, respectively, clearing denominators by positive scalings. Together with the $e_k$ these form a basis of $W$ since $\lambda$ fixes $L_0$ and the two kernels intersect trivially. Clear the coordinates of the standard lattice basis in this basis by a positive integer $N$. Set
\[
 z=[N]w,\qquad t_k=w^{e_k},\qquad x_i=w^{b_i},\qquad y_j=w^{b'_j}.
\]
The tuple $(t,x,y)$ is algebraically independent and $K(w)$ is finite over both $K(z)$ and $K(t,x,y)$ by full lattice rank. The exponent of $t_k$ in $z^{r^s a_i}$ is $Nr^s$ times the $u_k$-coordinate of $\lambda(v_i)$. Thus every actual input has strictly positive exponents in all common variables, even though individual $z_j$ may have negative exponents there. Inputs on the first side have no $y$-dependence, those on the second have no $x$-dependence, and common inputs involve only $t$.

Consequently the rewritten solution entries lie in
\[
 f(t,x)\in K[x^{\pm1}][[t]]^m,\quad
 g(t,y)\in K[y^{\pm1}][[t]]^{m_G},\quad C(t)\in K[[t]]^{m_0}.
\]
Each common multi-index receives finitely many terms. The matrices and inverses have entries in $K(t,x)$, $K(t,y)$ and $K(t)$ respectively, and powering acts coordinatewise. The equations hold after clearing denominators.

\noindent\textbf{Comparison of relations.} Put $\phi(w)=(w^{e_k})_k$ and let $H(t)$ be any finite list in $K[[t]]$. For every polynomial $R$ over $K$ we have
\[
\begin{aligned}
 &R(t,x,y,f,g,C,H)=0\\
 &\quad\Longleftrightarrow
 R\bigl(\phi(w),x(w),y(w),F([N]w),G([N]w),C([N]w),H(\phi(w))\bigr)=0 .
\end{aligned}
\]
Here $C$ on the right denotes the original compressed block in $z$ and on the left its expression in $t$. To see the equivalence, let $\mathcal A$ be the matrix with columns $e_k,b_i,b'_j$ in that order. A term with exponent label $\gamma$ on the left has label $\mathcal A\gamma$ on the right. The map is injective. For each product in $R$, every fixed $t$-multi-index on the left receives only finitely many contributions, since the coefficients of each factor are Laurent polynomials in $x,y$. On the right the original inputs have positive $w$-exponents, as do the monomials of $\phi$. The factors $x(w),y(w)$ introduce only finitely many Laurent shifts. Hence both coefficients are finite sums over exactly the same choices of terms. This argument also applies to the cleared system equations, since powering scales every label by $Q$.

Clearing rational coefficients now gives the comparison over $K(t,x,y)$. Extending the rational base to $K(w)$ does not change transcendence degree because the extension is algebraic. For the original blocks alone, substitution $z=[N]w$ is injective on power series and $K(w)/K(z)$ is finite, so the degrees agree with those over $K(z)$. Relative degrees follow by subtraction. This argument requires no change of variables on an unrestricted ring of formal series.

\noindent\textbf{Example of the change of variables.} For inputs $(1/2,1/3)$ and $(1/2,1/5)$ one can start directly with independent coordinates $z_1,z_2,z_3$. Take $t=z_1$, $x=z_2/z_1$ and $y=z_3/z_1$. Here the exponent of $t$ in the original chart is represented by $(1,0,0)$, for which nonnegativity and nonvanishing suffice for the pullback. The two systems then have inputs $(t,tx)$ and $(t,ty)$. Setting $x=\zeta$ gives a convergent one-variable germ at zero even though $\zeta$ has modulus one. The variable $y$ is left free. The same construction works with negative powers of $x$ in the input monomials because their $t$-degrees are positive.

\noindent\textbf{Good points.} Fix a common nonzero Laurent polynomial denominator for the matrix of $f$ and its inverse. Select a nonzero coefficient $p(x)$ of a $t$-monomial in it and clear Laurent monomials in $p$. Put $D_j=Q^j-1$ and let $\ell_x$ denote the length of $x$. A point $\zeta\in\mu_{D_j}^{\ell_x}$ is good for $j$ if $p(\zeta^{Q^i})\ne0$ for $0\le i<j$, where $\mu_D$ denotes the $D$-th roots of unity.

\begin{lemma}[periodic grid]\label{res:3}
The union of the good points over $j\ge1$ is Zariski dense in the \mbox{$x$-torus}. For each point good for $j$, the vector $f(t,\zeta)$ is a convergent germ satisfying an invertible rational Mahler system of base $Q^j$ in $s_0$ variables.
\end{lemma}

\noindent\textit{Proof.} Powering by $Q$ permutes the grid. A nonzero polynomial of total degree $\Delta$ has at most $\Delta D_j^{\ell_x-1}$ zeros there, by induction separating the leading coefficient in the last variable. Thus the excluded points number at most $j\deg(p)D_j^{\ell_x-1}$. For any fixed nonzero polynomial $R$, we have $j\deg(p)+\deg R<D_j$ for all sufficiently large $j$, leaving a good point off its zero set for each such $j$. The case of zero variables is immediate.

Along a good orbit the denominators remain nonzero as functions of $t$, also after powering $t$. The specialized equations follow coefficientwise after clearing denominators. Iterating $j$ times returns the parameter to $\zeta$ and gives an invertible matrix over $K(t)$. Convergence follows from the original germs because every substituted input is a monomial of positive common degrees times a root of unity. \hfill$\square$

\begin{lemma}[separation of the two blocks]\label{res:4}
Let $E\subseteq\operatorname{Frac}(K[[t]])$ be generated over $K(t)$ by the entries of $C(t)$ and all good vectors $f(t,\zeta)$ of Lemma~\ref{res:3}. Work in $\operatorname{Frac}(K(x,y)[[t]])$, where $x,y$ are jointly algebraically independent over $E$ by clearing denominators in $K[[t]]$ and comparing coefficients. Then
\[
 d_{E(x,y)}(f,g)=d_{E(x,y)}(f)+d_{E(x,y)}(g).
\]
\end{lemma}

\noindent\textit{Proof.} Select coordinate transcendence bases $f'$ over $E(x)$ and $g'$ over $E(y)$. Suppose a polynomial relation between them holds over $E(x,y)$. Clear denominators and group terms as
\[
 \sum_{\mu,\ell} P_{\mu,\ell}(x,f')\,y^\ell (g')^\mu=0,\qquad
 P_{\mu,\ell}\in E[x,X].
\]
Multiply through by a common nonzero element $h(t)$ of $K[[t]]$ clearing the finitely many \mbox{$E$-coefficients} into $K[[t]]$. The resulting identity lies in $K[x^{\pm1},y^{\pm1}][[t]]$. Only now do we apply the coefficientwise ring homomorphism
\[
 K[x^{\pm1},y^{\pm1}][[t]]\longrightarrow K[y^{\pm1}][[t]],\qquad x\longmapsto\zeta
\]
at a good point. It fixes $h(t)\ne0$, so we may cancel this factor in the target fraction field. No evaluation on the whole field $E(x,y)$ is being asserted. Each $P_{\mu,\ell}(\zeta,f'(t,\zeta))$ belongs to $E$ by construction. Independence of $g'$ over $E(y)$ and of the variables $y$ over $E$ forces every specialized coefficient to vanish. Each multi-index coefficient in $h(t)P_{\mu,\ell}(x,f')$ is a Laurent polynomial in $x$ vanishing on a dense set, hence zero. Independence of $f'$ over $E(x)$ now gives $P_{\mu,\ell}=0$ for every index. Thus the two bases together are independent. Moreover, $f$ and $g$ are algebraic over $E(x,y)(f',g')$. \hfill$\square$

\section{Transfer to the common value field}\label{sec:4}

We prove the two lower bounds
\begin{equation}
 d_{E(x,y)}(f)\ge d_U,\qquad d_{E(x,y)}(g)\ge d_V. \label{eq:2}
\end{equation}
Choose a single finite list $H(t)$ of complete good vectors such that, for each $g_0\in\{f,g\}$,
\[
 d_{E(x,y)}(g_0)=d_{K(t,x,y,C,H)}(g_0).
\]
For each list select a transcendence basis from its coordinates over $E(x,y)$. Algebraicity equations for the remaining coordinates involve only finitely many generators of $E$. Include the full good vectors used for either list in $H$. Both bases remain independent over the smaller field and their respective algebraicity equations are still available there.

Choose a coordinatewise $N$-th root $\delta$ of $\beta$. Its coordinates are contracting and multiplicatively independent. The tuple
\[
 \tau=(\delta^{e_1},\ldots,\delta^{e_{s_0}})
\]
has classes $u_k/N$ in $L_0$, hence is also contracting and multiplicatively independent. Pull back the original systems by $z=[N]w$ and the added ones by $t_k=w^{e_k}$. Iterate all systems to base $B=Q^J$, where $J$ is a common multiple of the chosen periods (use $J=1$ for an empty list).

\noindent\textbf{Avoiding poles.} For every nonzero $R\in K[t]$,
\[
 R([B^n]\tau)\ne0\quad\text{for all sufficiently large }n.
\]
Indeed, apply \cite[Theorem 2.2 and the remark following Definition 2.3]{NTT} with $T=B I_{s_0}$. Its eigenvalues are not roots of unity, and a nonzero integral vector $\kappa$ cannot satisfy $(\tau^\kappa)^{B^n}=1$ even once, by multiplicative independence. This verifies $T$-independence and hence condition (c) there. Apply this to the finitely many denominators of the iterated matrices of $H$ and their inverses in $t$. This step covers polar hypersurfaces in any dimension.

Shift $\delta$ to $[B^{n_0}]\delta$ far enough that all these denominators remain nonzero for the entire subsequent orbit and all germs converge. The original systems remain regular and transport preserves their value fields separately. The added values $H_*$ are regular values of the systems in $t$ at $[B^{n_0}]\tau$, so they belong to $P_0$. We never evaluate $H$ at an unshifted singular point.

Write $w_\sharp=[B^{n_0}]\delta$ and denote the pulled-back blocks by $\widetilde F,\widetilde G,\widetilde C,\widetilde H$. In particular
\[
 [N]w_\sharp=[B^{n_0}]\beta,\qquad
 \phi(w_\sharp)=[B^{n_0}]\tau.
\]
The same identities hold along the remaining orbit with $n_0$ replaced by $n_0+n$. Thus regularity in the original coordinates and pole avoidance in $t$ give regularity in $w$ for every block. The coordinates of $w_\sharp$ remain multiplicatively independent, algebraic and contracting. Put $F_\sharp=\widetilde F(w_\sharp)$, and similarly for $G_\sharp,C_\sharp$. Transport and compression give
\[
 K(F_\sharp)=K(U_*),\qquad K(G_\sharp)=K(V_*),\qquad K(C_\sharp)=K(C_*).
\]
We have $\widetilde H(w_\sharp)=H_*$ directly. Apply \cite[Theorem 2.1]{AFdisjoint} separately to the full direct sums $(\widetilde F,\widetilde C,\widetilde H)$ and $(\widetilde C,\widetilde H)$. By the comparison in Section~\ref{sec:3},
\[
\begin{aligned}
 d_{E(x,y)}(f)
 &=d_{K(t,x,y,C,H)}(f)\\
 &=d_{K(w)}(\widetilde F,\widetilde C,\widetilde H)
   -d_{K(w)}(\widetilde C,\widetilde H)\\
 &=d_K(F_\sharp,C_\sharp,H_*)-d_K(C_\sharp,H_*)\\
 &=d_{K(C_*,H_*)}(U_*)\ge d_{P_0}(U_*)=d_U .
\end{aligned}
\]
The inequality uses $K(C_*,H_*)\subseteq P_0$. Empty auxiliary blocks can be replaced by the constant $1$. Replacing $\widetilde F$ by $\widetilde G$ at the same point proves the other half of \eqref{eq:2}.

Equation \eqref{eq:1}, extension of the coefficient field, Lemma~\ref{res:4} and \eqref{eq:2} give
\[
 d_{UV}=d_{K(t,x,y,C)}(f,g)
 \ge d_{E(x,y)}(f,g)=d_{E(x,y)}(f)+d_{E(x,y)}(g)\ge d_U+d_V.
\]
The reverse inequality is subadditivity. This argument uses no assertion that independence persists under arbitrary enlargement of the common field.

\section{When the common space has no contracting class}\label{sec:5}

If $\nu|_{L_0}=0$, then $P_0=K$. Use the same compression, without any common input. The nonzero input classes on each side project into $L_i/L_0$ with strictly positive value of the induced functional. Choose a rational dual basis on each quotient positive on its finite projected input list, by Lemma~\ref{res:2}. Lift the corresponding primal bases to the two spaces and complete with a rational basis of $L_0$ (empty if $L_0=0$). Together these vectors form a basis of $W$ because $W/L_0=(L_1/L_0)\oplus(L_2/L_0)$. Divide the resulting basis vectors by a common positive integer to make the coordinates of every input exponent integral. Denote the corresponding monomial variables by $x,y,t$, respectively, allowing a finite root cover of $z$.

The entries of the two solution lists now lie in $K[t^{\pm1}][[x]]$ and $K[t^{\pm1}][[y]]$ respectively. Each original input monomial has strictly positive exponents in its own quotient variables, so only finitely many terms contribute to a given quotient multi-index. No unrestricted substitution of $t$ into a power series is required. Polynomial relations after clearing rational coefficients can be compared in both charts. A finite product of the input series is supported in the semigroup generated by their input monomials, up to finitely many translates. Each exponent receives finitely many contributions by positivity in the original chart and by positivity in the quotient blocks in the new chart. The change of exponents is injective and the two rational function fields have a common finite monomial extension.

Choose coordinate transcendence bases for the two lists over $K(t,x)$ and $K(t,y)$. In a joint polynomial relation cleared over $K(t)[x,y]$, group by monomials in the second basis and $y$ as in Lemma~\ref{res:4}. Here $P_{\mu,\ell}\in K(t)[x,X]$ and the identity lies in $K(t)[[x,y]]$. Extract each multi-index coefficient of $x$ instead of evaluating at a torsion point. This gives a relation over $K(t)$ among the monomials $y^\ell(g')^\mu$. Independence on the second side forces all these coefficients to vanish, and independence on the first side finishes the argument. Thus the functional degrees add over $K(t,x,y)$. By \cite[Theorem 2.1]{AFdisjoint} on the original compressed blocks separately and together, their value degrees add over $K$.

\noindent\textbf{Completion of the proof of Theorem~\ref{res:1}.} Both cases give additivity for full blocks in finite dimension, hence for arbitrary finite tuples by Section~\ref{sec:2}. For general $L_i$, select maximal independent subtuples of $u,v$ separately over $P_0$. If their concatenation satisfied a nonzero polynomial relation over $P_0$, choose finite-dimensional $A_i\subseteq L_i$ supporting $u,v$ respectively and $A_0\subseteq L_0$ supporting all coefficients. Such spaces exist because each algebraicity equation uses only finitely many generators. Replace $A_i$ by $A_i+A_0$ for $i=1,2$. Now
\[
 P(A_0)\subseteq P(A_1\cap A_2)\subseteq P_0.
\]
The chosen subtuples remain separately independent over the middle field, which also contains the relation. This contradicts finite-dimensional additivity. The remaining coordinates are algebraic over the corresponding bases over $P_0$, proving the degree formula. A common element transcendental over $P_0$ would give $1=2$ by taking it in both lists. The reverse inclusion is monotonicity. \hfill$\square$

\section{Least input spaces and intersections}\label{sec:6}

\begin{corollary}\label{res:5}
Every $\xi\in P(V)$ has a unique least rational subspace $S_\xi$ with $\xi\in P(S_\xi)$. It is finite-dimensional. For any nonempty family of rational subspaces $(L_i)_{i\in I}$,
\[
 \bigcap_{i\in I}P(L_i)=P\left(\bigcap_{i\in I}L_i\right).
\]
\end{corollary}

\noindent\textit{Proof.} Among finite-dimensional spaces supporting $\xi$, choose one of minimum dimension, say $S_\xi$. For every $L$ supporting $\xi$, Theorem~\ref{res:1} shows that $S_\xi\cap L$ also supports it. Minimal dimension forces $S_\xi\cap L=S_\xi$. Thus $S_\xi$ is least, proving uniqueness. If $\xi$ belongs to every $P(L_i)$, then $S_\xi$ is contained in their common input space, proving the nontrivial inclusion. \hfill$\square$

For example, the fields attached to the spans of $\{[2],[3],[5]\}$ and $\{[2],[3],[7]\}$ intersect in the field attached to the span of $\{[2],[3]\}$, by unique factorization.

\noindent\textbf{Fredholm values.} Write $f_q(u)=\sum_{n\ge0}u^{q^n}$. For the classical study of algebraic independence of Fredholm values see Loxton and van der Poorten \cite{LvP}. Adamczewski and Faverjon \cite[Theorems 1.1 and 1.5]{AFdisjoint} treat disjointness of one-variable value algebras and describe algebraic relations among Fredholm values and their derivatives. In particular the values $f_q(\alpha_i)$ at multiplicatively independent algebraic arguments in the punctured open unit disk are algebraically independent. Here the question is whether their sum can be obtained algebraically from arbitrary multivariate systems whose input classes all lie in a single proper subspace of the span of the argument classes.

\begin{proposition}[realization by sums]\label{res:6}
The least spaces are exactly zero and the finite-dimensional contracting spaces. More precisely, let $[\alpha_1],\ldots,[\alpha_h]$ be any basis of such a nonzero space $L$ with $0<|\alpha_i|<1$. For any base $q$ in the fixed class, put
\[
 \xi=\sum_{i=1}^{h}\sum_{n\ge0}\alpha_i^{q^n}.
\]
Then $S_\xi=L$. Consequently for any contracting space $L$ (of arbitrary dimension) and any rational subspace $L'$,
\[
 P(L)\subseteq P(L')\quad\Longleftrightarrow\quad L\subseteq L'.
\]
\end{proposition}

\noindent\textit{Proof.} Algebraic numbers have least space zero. If $\nu$ vanishes on a least space, the corresponding number is algebraic. Finite dimensionality follows from Corollary~\ref{res:5}. A basis of contracting classes exists in every finite-dimensional contracting space by Section~\ref{sec:2}.

\noindent\textbf{Reduction to functions.} Write $\Phi(Z)=\sum_{i=1}^h f_q(Z_i)$. Since $\Phi(Z)=\sum_i Z_i+\Phi([q]Z)$, the vector $(\Phi,1)^{\mathsf T}$ satisfies a full system with a polynomial unipotent matrix and polynomial inverse. In particular $\xi\in P(L)$.

Suppose $\xi\in P(S')$ for a proper subspace $S'\subsetneq L$. Choose finitely many full value vectors with input classes in $S'$ such that $\xi$ is algebraic over the field they generate over $K$. Apply the compression of Section~\ref{sec:2} to them and $(\Phi,1)^{\mathsf T}$ together in the ambient space $L$. Use $Y(z)$ for the compressed competing block, taking $Y=1$ if the list is empty. Write the common power as $r=q^a$ and the shifted first coordinate as
\[
 \Phi_0(z)=\sum_{i=1}^{h}\sum_{n\ge0}\eta_i^{q^n}z^{q^n p_i},
 \qquad p_i=r^s a_i .
\]
The series retains the original $q$ because iteration changes only the system matrix. The independent positive integral vectors $p_i$ represent $r^s[\alpha_i]$. Since $\eta_i\beta^{p_i}=\alpha_i^{r^s}$,
\[
 \Phi_0(\beta)=\sum_{i=1}^h\sum_{n\ge as}\alpha_i^{q^n}
 =\xi-\sum_{i=1}^h\sum_{0\le n<as}\alpha_i^{q^n}.
\]
The correction belongs to $K$, and transport preserves the field generated by the competing vectors. Thus $\Phi_0(\beta)$ is algebraic over $K(Y(\beta))$. Apply \cite[Theorem 2.1]{AFdisjoint} to the full systems $(\Phi_0,1,Y)$ and $(1,Y)$ at the same regular independent point. Subtraction gives
\[
 d_{K(z,Y)}(\Phi_0)=d_{K(Y(\beta))}(\Phi_0(\beta))=0.
\]

\noindent\textbf{Weighted differentiation.} Identify the rational exponent space with $L$ as in Section~\ref{sec:2}. Choose a nonzero rational linear form $\omega$ vanishing on $S'$ and scale it to be integral on the exponent lattice. On $K[[z]]$ and its fraction field use the derivation
\[
 \mathcal D=\sum_j\omega(\varepsilon_j)z_j\frac{\partial}{\partial z_j},
 \qquad \mathcal D z^\gamma=\omega(\gamma)z^\gamma,
\]
where $\varepsilon_j$ are the standard lattice vectors. Every exponent in $Y$ is a sum of input exponents in $S'$, so $\mathcal DY=0$. In particular $\mathcal D$ preserves $F_0=K(z,Y)$. It also preserves $F_1=F_0(\Phi_0)$. Indeed, for the minimal polynomial $R(X)$ of $\Phi_0$ over $F_0$,
\[
 \mathcal D\Phi_0=-\frac{(\mathcal D R)(\Phi_0)}{R'(\Phi_0)}\in F_1,
\]
where $\mathcal D R$ differentiates only the coefficients and $R'(\Phi_0)\ne0$ by separability. For $m=[F_1:F_0]$, the $m+1$ elements $\mathcal D^j\Phi_0$ with $0\le j\le m$ are linearly dependent over $F_0$. Clearing denominators gives
\begin{equation}
 \sum_{j=0}^m B_j\mathcal D^j\Phi_0=0,\qquad B_j\in K[z,Y],
 \label{eq:3}
\end{equation}
with at least one $B_j$ nonzero as a power series.

\noindent\textbf{Weight extraction.} For a series $U$, let $U_{[\sigma]}$ retain exactly the monomials of weight $\omega(\gamma)=\sigma$. The coefficients $B_j$ together have only finitely many weights, forming a nonempty set $\Omega_0$, since each $B_j$ is a polynomial in $z$ and the weight-zero entries of $Y$. The nonzero weights of $\Phi_0$ are exactly
\[
 \mathcal W=\{q^n\omega(p_i):\ \omega(p_i)\ne0,\ n\ge0\}.
\]
At least one $\omega(p_i)$ is nonzero because the $p_i$ span $L$. Moreover $q^np_i=q^{n'}p_{i'}$ forces $i=i'$ by independence and then $n=n'$. Thus terms of equal weight have distinct monomials and nonzero coefficients. In particular $\mathcal W$ is infinite.

Put $\Delta=\max\Omega_0-\min\Omega_0$ and fix $k$ with $q^k>\Delta$. All weights in $\mathcal W\cup\{0\}$ except possibly the finitely many from $n<k$ are divisible by $q^k$. Let $\Theta$ bound the absolute values of the exceptions and zero. For $\sigma\in\mathcal W$ with $|\sigma|>\Theta+\Delta$, no distinct weight in $\mathcal W\cup\{0\}$ lies within distance $\Delta$ of $\sigma$. Indeed, any such nearby weight would also be divisible by $q^k$.

Fix $\rho_0\in\Omega_0$ with $(B_j)_{[\rho_0]}\ne0$ for some $j$. If $\sigma'+\rho'=\sigma+\rho_0$ with $\sigma'\in\mathcal W\cup\{0\}$ and $\rho'\in\Omega_0$, then $|\sigma'-\sigma|\le\Delta$. For the large weights just considered this forces $\sigma'=\sigma$ and $\rho'=\rho_0$. Taking the weight $\sigma+\rho_0$ in \eqref{eq:3} therefore gives
\[
 (\Phi_0)_{[\sigma]}\sum_{j=0}^m \sigma^j (B_j)_{[\rho_0]}=0.
\]
This extraction is coefficientwise in $K[[z]]$. Each monomial has finitely many decompositions in a product, even for signed weights or an infinite weight-zero part. The first factor is nonzero. Since $K[[z]]$ is a domain, the nonzero polynomial $\sum_j (B_j)_{[\rho_0]}X^j$ over its fraction field has infinitely many distinct roots, a contradiction. Equivalently, any $m+1$ such weights give an invertible Vandermonde matrix, forcing every $(B_j)_{[\rho_0]}$ to vanish. Corollary~\ref{res:5} gives $S_\xi\subseteq L$, so $S_\xi=L$.

\noindent\textbf{Inclusions.} If $P(L)\subseteq P(L')$, each contracting line in $L$ lies in $L'$ by the one-dimensional case and leastness. These lines span $L$. Indeed, for $v\in L$ with $\nu(v)=0$, take $u\in L$ with $\nu(u)>0$ and write $v=(v+u)-u$. The converse follows by monotonicity. \hfill$\square$

\medskip\noindent\textbf{Scope.} The sum in Proposition~\ref{res:6} belongs to the field generated by its individual line values. Nevertheless, when $h>1$, its least space is $L$. This illustrates the distinction between a single competing space and a collection of spaces whose combined span contains $L$. The companion paper \cite{KatoProfiles} studies products that separate a space from such collections. The arguments here do not use that separation result and do not settle the intersection problem for arbitrary downward closed families.

\section*{AI disclosure}

ChatGPT (GPT-6.3 Astra), including the use of Codex, was used to develop and verify mathematical arguments, investigate prior work, draft and revise the manuscript, and prepare and check the \LaTeX{} source and PDF. Its contributions include the periodic specialization argument for Theorem~\ref{res:1} and the weighted differentiation proof of Proposition~\ref{res:6}.

Claude Opus 5.6 provided AI review of successive drafts. It proposed the contracting-line assertion and a difference Galois approach in related work. It also suggested the higher-dimensional retraction, the order of the coordinate constructions, the use of a vanishing theorem for pole avoidance, the least-space consequence and the classification of realizable least spaces.

\end{document}